\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,hmargin=1.08in,top=1in,bottom=1in,headsep=.19in]{geometry}
\usepackage{amsmath,amssymb,amsthm,libertine}
\usepackage[libertine]{newtxmath}
\usepackage{microtype,booktabs,xcolor}
\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,pdfauthor={Josh Winters},pdftitle={Simultaneous tripod covers for triangles and disconnected six-vertex graph tensors},pdfsubject={graph tensors, asymptotic rank, three-block bound, Ptolemy inequality, tripod cover},pdfkeywords={graph tensors, asymptotic rank, three-block bound, Ptolemy inequality, tripod cover}]{hyperref}
\newtheorem{theorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}
\ifdefined\pdfglyphtounicode
  \newcommand{\mapdelimiter}[2]{%
    \pdfglyphtounicode{#1big}{#2}\pdfglyphtounicode{#1Big}{#2}%
    \pdfglyphtounicode{#1bigg}{#2}\pdfglyphtounicode{#1Bigg}{#2}}
  \mapdelimiter{parenleft}{0028}\mapdelimiter{parenright}{0029}
  \mapdelimiter{bracketleft}{005B}\mapdelimiter{bracketright}{005D}
  \mapdelimiter{floorleft}{230A}\mapdelimiter{floorright}{230B}
  \mapdelimiter{ceilingleft}{2308}\mapdelimiter{ceilingright}{2309}
  \pdfglyphtounicode{summationtext}{2211}
  \pdfglyphtounicode{summationtext.1}{2211}
  \mapdelimiter{braceleft}{007B}\mapdelimiter{braceright}{007D}
\fi
\allowdisplaybreaks[1]
\begin{document}
\title[Simultaneous tripod covers]{Simultaneous tripod covers for triangles\\ and disconnected six-vertex graph tensors}
\author{Josh Winters}
\address{FriendMachine}
\date{29 December 2026}
\begin{abstract}
A single distribution of three-point pseudometrics can cover
all triangles in a finite Ptolemy space at the quadratic bound
when each triangle has its own copy of the vertices. We give an
exact integral formula for the least cost. A second construction
covers four prescribed sites while retaining the diameter of the
ambient space. These results give equality of the Ptolemy--Zhou
and three-block bounds for disjoint unions of weighted triangles
and bipartite graphs, and for a weighted quartet with bipartite
components. Together with the five-vertex theorem of Wang, Cao,
Li and Gao, they cover every disconnected graph on six vertices
with nonnegative edge weights. Under the stated spectral and rectangular matrix multiplication inputs this determines the
asymptotic rank exponent over every field.
\end{abstract}
\maketitle

\section{Compatibility across components}
Two disjoint weighted triangles may prefer quite different shapes.
Even in the simplest case a single edge of unit weight prefers
a diameter of one, while a triangle with three unit weights prefers
three equal sides of length $3/4$ at unit quadratic cost. Indeed
equal masses bound the perimeter by $9/4$, and equality makes the
three potentials equal. Optimizing the components separately
can therefore overestimate the best common three-block score.
We ask how to choose shapes that work simultaneously.

On a finite nonempty set $V$, write $\Delta$ for its probability simplex.
For a symmetric nonnegative table $D$ with zero diagonal and
nonnegative edge weights $W$, put
\[
 Z(D)=\max_{p\in\Delta}2p^\top Dp,\qquad W:D=\sum_{i<j} W_{ij}D_{ij}.
\]
A \emph{tripod} is a pseudometric obtained by assigning the labels
in $V$ to at most three points of a metric space.
Its distances between distinct blocks $i,j$ have the form $a_i+a_j$
with nonnegative arms. Indeed, for three points take
$a_i=(d_{ij}+d_{ik}-d_{jk})/2$. Two points give a cut.
Define
\[
 L_3(W)=\max_{T\ \mathrm{tripod},\, Z(T)\le1}W:T .
\]
The maximum exists since $Z$ bounds every entry by testing two
equal masses and there are only finitely many partitions. A Ptolemy pseudometric satisfies
$D_{ij}D_{kl}\le D_{ik}D_{jl}+D_{il}D_{jk}$ for every ordered quadruple.
Write $B_{\rm PZ}$ for the same maximum over Ptolemy pseudometrics.
Every tripod is feasible after normalization, since in a quadruple
two of the four labels share a position.

\subsection*{Tensor inputs and normalization}
Fix a field $\mathbb F$. On each edge put
$\sum_{a=1}^{2^{\lfloor tW_{ij}\rfloor}} e_a\otimes e_a$
for the edge $ij$.
Take the tensor product over edges and group the factors at each
vertex to obtain $T_{\mathbb F}(W;t)$. As in \cite[(2.5)]{Wang}, put
\[
 \Gamma_{\mathbb F}(W)=\lim_{t\to\infty}
 t^{-1}\log_2\operatorname{rank}_{\mathbb F} T_{\mathbb F}(W;t),
\]
where rank counts sums of products over the vertices. We use
\[
 L_3(W)\le\Gamma_{\mathbb F}(W)\le B_{\rm PZ}(W).
\]
For the upper bound we assume \cite[Proposition~3]{Wang}, which
represents the exponent by normalized spectral tables satisfying
Ptolemy and $Z\le1$.

For the lower bound we assume the exact rectangular matrix
multiplication exponent over every field \cite{Rectangular} in
the tensor rank formulation of \cite[(2.6) and Lemma~1]{Wang}.
Fixing internal edge labels and grouping vertices into three
blocks cannot increase rank. This yields a matrix multiplication
tensor with dimension exponents the three sums of crossing weights,
up to rounding errors of order $1/t$. In descending order
$x\ge y\ge z\ge0$ the assumed exponent is
\[
 U(x,y,z)=x+y+\frac{((x+y)z-xy)_+^2}{4xyz},
\]
with zero correction when $z=0$. The upper estimate in
\cite[Proposition~6.2]{ZhouCP} alone would not give this lower
bound. In particular the unit triangle gives
$\langle 2^t,2^t,2^t\rangle$ at integer $t$. The value
$\omega_{\mathbb F}=U(1,1,1)=9/4$ is part of the external input.

To identify $U$ with the tripod optimum for this partition,
assign weights $x,y,z$ to pairs $12,13,23$. For $xyz>0$ put
$S=xy+xz+yz$ and $p=(xy,xz,yz)/S$. When $p_1\le1/2$, the
weights are $4Cp_ip_j$ with $C=S^2/(4xyz)=U$, so the mass
test gives the upper bound $C$. Equality holds at
$d_{ij}=(1-2p_k)/(4p_ip_j)$ for distinct $i,j,k$. Indeed
$4p_ip_jp_k(d_{ij}+d_{ik}-d_{jk})=(1-2p_j)(1-2p_k)\ge0$,
and $dp=\mathbf1/2$. The quadratic is concave on the simplex
by the arm representation, so $Z(d)=1$. For $xy>0$ and
$z\le xy/(x+y)$, use monotonicity from the endpoint and the
cut isolating vertex 1 to get $x+y$. If $y=0$ the same cut
suffices directly. Maximizing over partitions gives $L_3$.

Zhou asks whether $\Gamma_{\mathbb F}=L_3$ always holds
\cite[Problem~8.2]{Zhou}. We use the tensor inputs only for
the conditional tensor consequences.

\begin{theorem}\label{graph}
For every choice of nonnegative edge weights the equality
$B_{\rm PZ}(W)=L_3(W)$ holds in each of the following cases.
\begin{enumerate}
\item A disjoint union of triangles and bipartite graphs, in any number.
\item A graph on four vertices together with disjoint bipartite components.
\item Any graph on six vertices whose positive-weight support is
disconnected, counting isolated vertices. This uses
\cite[Theorem~8]{Wang} for the $5+1$ split. That theorem gives the
metric equality for arbitrary nonnegative weights with at most
five vertices incident to positive edges, without a connectivity
assumption.
\end{enumerate}
Consequently $\Gamma_{\mathbb F}(W)=L_3(W)$ in all these cases under
the stated inputs.
\end{theorem}

Wang et al.\ \cite[Theorems~8 and~13, Corollary~21]{Wang}
handle five active vertices and a weighted cycle with the ambient
diameter, including disjoint bipartite attachments. The first two
assertions here address the simultaneous use of many triangles
and the replacement of the cycle by a general quartet. Together with the five-vertex theorem they imply
the third. For $5+1$ restrict to the five vertices. The score and
$L_3$ are unchanged upon adjoining an isolate, while $Z$ can only
increase. Splits $4+2$ and $4+1+1$ use the second assertion. All
other splits have parts of size at most three. A disconnected
support need not have a disconnected placement in the metric.

\subsection*{A partition test}
For any fixed assignment to three colors let $d_i$ be the total
weight across the cut of color $i$. The score for arms $a_i$ is
$\sum_i a_i d_i$. Its bound by the full three-tip cost for every
$a_i\ge0$ is equivalent to
\[
        d_i\le1\quad(i=1,2,3),\qquad
        \sum_i\sqrt{1-d_i}\ge1.
\]
Indeed the cost is $\max_{p\in\Delta_3}\sum_i a_i4p_i(1-p_i)$.
The set of vectors dominated by a vector $(4p_i(1-p_i))_i$ is closed,
convex by concavity, and downward closed. Separation by a nonnegative
normal therefore proves the asserted equivalence to existence of
such a $p$ dominating $d$. The allowed intervals for $p_i$ have ends
$(1\pm\sqrt{1-d_i})/2$. Their lower ends must sum to at most one,
and their upper ends always sum to at least one. Testing all
assignments gives exactly $L_3(W)\le1$, since unused tips may be
copied from occupied ones when optimizing.

\section{An integral inequality for the triangle envelope}

For a Ptolemy pseudometric $D$ on a finite nonempty set put
\[
 f(s)=\max_{x,b,c}\{D_{xb}+D_{xc}+sD_{bc}\},\quad 0\le s\le1.
\]
Allow repetition. The intercept at zero is twice the diameter.
$P=f(1)$ is the maximum perimeter. For every $0\le t\le1$ we claim
\[
 \boxed{\quad
       4(1-t)P+2\int_0^t f(s)\,ds\ \le\ (3-t)^2 Z(D).
 \quad} \tag{1}
\]
The proof will give a probability witnessing the inequality.
All the integrals here can be evaluated by finite sums of affine
pieces.

\subsection*{Two five-site comparisons}

Take endpoints at distance $L$, with distances $A_i,B_i$
respectively to three vertices $y,u,v$. We also allow the second
endpoint to be a random vertex, with $L,B_i$ replaced by their
means. Triangle and Ptolemy inequalities involving this endpoint
once are linear in these quantities, so remain valid. Write
\[
 a=A_y,\quad b=B_y,\quad X=A_u+A_v,\quad Y=B_u+B_v,\quad
 d=D_{uv},\quad U=D_{yu}+D_{yv}.
\]
The excess and triangle slack are
\[
      E=U+d+L-a-b-X-Y,\qquad g=a+b-L\ge0 .
\]
When $a,b\le L$,
\[
        L E\le g(d-L). \tag{2}
\]
Indeed $L U\le aY+bX$ by two Ptolemy comparisons. In fact
\[
 g(d-L)-LE=(aY+bX-LU)+(L-a)(Y-d)+(L-b)(X-d)\ge0.
\]
If $L=0$ under these hypotheses, $a=b=0$ and
$U\le 2a+X,\ d\le Y$ imply $E\le0$ directly.

\par\emph{Diameter case.} If $a,b,d\le L$, then $E\le0$.
\par\emph{Shortest side case.} If $d$ is a shortest side of the triangle, then $E\le g$
  with \textbf{no} hypotheses on $a,b$. Indeed if $a\ge L$,
  $U\le2b+Y,\ d\le X$ give $E\le g$. Interchange endpoints
  for $b\ge L$. Otherwise
  $2d\le U$, and $2U\le2a+2b+X+Y$, so $d+E\le2L+g$.
  Here $L>0$. If $E>g$, then $d<2L$, so (2) gives
  $LE\le g(d-L)\le gL$, a contradiction.

\subsection*{Records of maximizing triples}

For $s<1$ choose a maximizing triple $(x,b,c)$ in $f(s)$.
As $f$ is a finite maximum of affine functions, we can take the
choice constant on each open linearity interval. Choices at the
finitely many breakpoints do not affect any integral.
Write
\[
   A_s=D_{xb}+D_{xc},\qquad C_s=D_{bc},\qquad
   \lambda_s=e_x+(e_b+e_c)/2 .
\]
The base $C_s$ is shortest by permuting the vertices. The intercepts $A_s$ are nonincreasing
and the slopes $C_s$ nondecreasing by comparing two maxima.
Take a maximum-perimeter triple with sides $p\ge q\ge r$
and let $\omega$ count its vertices with multiplicity.
Using the two longest sides as the intercept at parameter one
gives $A_s\ge p+q$ by comparing the two supporting lines
at $s$ and at one.

\textbf{First cross term.} For any $s,h<1$ in the parameter interval,
\[
          2\lambda_s^\top D\lambda_h\ge A_s+A_h+C_h. \tag{3}
\]
First pair $x$ with $b$ from the triple at $s$. For the other
triple use its center as $y$ and its base as $uv$. The second
five-site comparison gives
\[
      2(a+b_{\rm dist})+X+Y\ge 2L+U+d .
\]
Here $b_{\rm dist}$ denotes the second endpoint's distance
to $y$, to distinguish the vertex named $b$. Average over
the two possible second endpoints $b,c$. The left side averages to $2\lambda_s^\top D\lambda_h$
and the right side to $A_s+A_h+C_h$. We will choose $h\ge s$
to use the larger slope.

\textbf{Second cross term.} For $s<1$,
\[
                 \lambda_s^\top D\omega\ge P+A_s/2. \tag{4}
\]
Use $x$ as the first endpoint and a uniform choice of $b,c$ as
the second. Thus $L=A_s/2$. On the maximum-perimeter triple
we have $B_i\le L$ at \textbf{every} vertex $i$, since moving $x$
to $i$ leaves $sD_{bc}$ unchanged and cannot increase the
maximized objective. The two vertices opposite the shorter
sides $q,r$ are joined by the longest side $p$. Their distances
from $x$ sum to at most $q+r$ by replacing the third vertex by $x$ in the perimeter comparison.
Since $q+r\le p+q\le2L$, at least
one of them, say $y$, has $A_y\le L$. Its opposite side is at
most $q\le L$. The first five-site comparison now gives (4).

Set $\mu=(1-t)\omega+\int_0^t\lambda_s\,ds$, of mass $3-t$.
The diagonal of the parameter square is immaterial. Integrating
(3) on $s<h$ counts the larger-index slope $C_h$ with factor $h$.
Together with (4) this gives
\[
\begin{aligned}
 2\mu^\top D\mu
 &\ge 4(1-t)^2P+
 4(1-t)\int_0^t(P+A_s/2)\,ds+
 2\int_0^t(tA_s+sC_s)\,ds\\
 &=4(1-t)P+2\int_0^t f(s)\,ds .
\end{aligned}
\]
Normalize $\mu$ to prove (1). No spectral inputs, CAT(0)
comparisons or five-vertex domination theorem were needed.

\section{The price of a family of triangles}

Let $W$ be a list of disjoint triangles. On triangle $i$ put
nonnegative weights $u_i\ge v_i\ge w_i$ in decreasing order.
A bipartite component may be represented by a degenerate triangle with two zero weights, or replaced for these bounds by a
single edge of its total weight. It can always use the two
most distant colors, and no wire exceeds the diameter.

Normalize $L_3(W)\le1$ and put $T=\sum_i(u_i+v_i)$, the maximum
cut. Discard the trivial $T=0$. Define
\[
      m=(1-\sqrt{1-T})/2,\qquad k=(1-m)/m\ge1,\qquad
      T=\frac{4k}{(1+k)^2}.
\]
The criterion for $L_3\le1$ given $0<T\le1$ is
\[
 \boxed{\qquad
    W_I:=\sum_{i\in I}w_i\ \le\ kV_I(1-V_I/T),\qquad
    V_I:=\sum_{i\in I}v_i
 \qquad} \tag{5}
\]
for every subset $I$. It suffices to check prefixes in decreasing
order of $w_i/v_i$ with $v_i>0$, breaking ties arbitrarily.
Indeed the linear interpolation between successive prefix sums
is the upper boundary for fractional choices by sorting, and
the right side is concave.

To prove the criterion fix a tripod with sorted intertip
distances $d_1\ge d_2\ge d_3$. Each triangle can realize the
larger of
\[
       (u_i+v_i)d_1,\qquad u_i d_1+v_i d_2+w_i d_3
\]
by collapsing the lightest edge or assigning all colors, and
no assignment does better by rearrangement. Thus we can test
the aggregate three-edge weights
\[
                       (T-V_I,V_I,W_I)
\]
against unit tripods. These weights are sorted and occur with
a single coloring, with block cuts $T,T-V_I+W_I,V_I+W_I$.
Use the three distinct color pairs on each triangle in $I$ and
the first pair on both heavy edges elsewhere. Put $\beta=(1-m)(1-V_I/T)$, $\gamma=(1-m)V_I/T$.
Then the first two weights are $4m\beta,4m\gamma$ and the right side of
(5) is $4\beta\gamma$. Thus (5) suffices by the probability $(m,\beta,\gamma)$.

Conversely if $\beta\ge m$, (5) is automatic from $W_I\le V_I$.
Otherwise all masses are at most half. At $W_I=4\beta\gamma$ the three
square roots of one minus each block cut are $1-2m,1-2\beta,1-2\gamma$,
summing to one. Increasing the last weight violates a cut or
the partition test of Section~1.
This proves necessity including $m=1/2$.

\subsection*{A triangle and an edge}
For a unit triangle and a disjoint unit edge, the best common
score is $25/8$. Indeed divide all four weights by a candidate
cost $C\ge3$, so $T=3/C$. The sole nontrivial test in (5) becomes
$1\le 2k/3$. Since $C=3(1+k)^2/(4k)$ increases for $k\ge1$,
the least feasible value occurs at $k=3/2$, giving $25/8$.
Optimizing the two components separately would give
$9/4+1=13/4$, an excess of $1/8$.

\subsection*{The upper bound}

By rearrangement and the definition of $f$, the score on $D$ is
at most
\[
 \left(T-2\sum v_i\right)f(0)/2+
                  \sum_{v_i>0}v_i f(w_i/v_i). \tag{6}
\]
Write $F(z)=\min\{z,kz(1-z)\}$ for $0\le z\le1/2$.
It is concave nondecreasing with slopes in $[0,1]$. The right
side of (6) is at most
\[
                         T\int_0^{1/2} f(F'(z))\,dz. \tag{7}
\]
For constant $f$ there is equality. For $f(s)=(s-h)_+$ with
$0\le h\le1$ (6) equals
$\max_I(W_I-h V_I)$, at most $T\max_z(F(z)-hz)$ by (5).
The latter equals (7) by decreasing slopes. All convex
nondecreasing piecewise linear $f$ are covered by adding a
constant and nonnegative multiples of these functions.

If $k\ge2$, (7) is $TP/2\le4P/9\le Z(D)$ by (1) at zero.
If $1\le k\le2$, set $t=2-k$. Up to $z=1-1/k$ the slope is
one, then $k(1-2z)$ decreases from $t$ to zero. Consequently
(7) is exactly the left side of (1) divided by $(3-t)^2$.
Thus $W:D\le Z(D)$ as claimed.

\section{Sharp cost and simultaneous use}

In fact the least total tripod price for independent assignments
covering all the triples in $D$ simultaneously is
\[
   \max_{0\le t\le1}
       \frac{4(1-t)P+2\int_0^t f(s)\,ds}{(3-t)^2}. \tag{8}
\]
For a precise meaning, take one copy of each ordered triple, repetitions allowed,
with three separate vertices. Ask to cover its three distances, imposing nothing
between copies. One term chooses three arms, common to all
copies, and maps every copy into the three tips. Charge the
quadratic maximum over the tips. Minimize the sum of charges
over all finite covers, allowing expected distances to exceed the
targets. Equivalently use a probability distribution on normalized
shapes with an overall multiplier. Let $K$ be the convex hull of the
vectors of assigned distances on all copies, using shapes of
cost at most one. This hull is compact. Each tip distance is at
most one, the feasible shapes form a closed set, and each copy
has just $3^3$ assignments. A target vector $d$ can be covered
at cost at most $c$ exactly when $d\in cK-\mathbb R_+^{\dim d}$.
This set is closed by compactness. A strictly separating normal
$W$ must be nonnegative by downward closure. Its support value
on $K$ is $L_3(W)$, since unused tips may duplicate occupied
ones. Every nonzero nonnegative $W$ has positive support value
by a cut, so we can normalize it to one. Thus the least cost
is the maximum of $W:d$ over $W\ge0$ with $L_3(W)\le1$.
Repeated copies do not change the cost. One may assign them
identically in each term, or discard the extras from any cover.
Section~3 bounds this maximum by (8) even without Ptolemy.

For the reverse, fix $t$, use $k=2-t$, $T=4k/(1+k)^2$ and break the graph of
$F$ into intervals where $f$ is affine on the slope range, also
splitting at the change from slope one. For each interval of
width $\ell$ and rise $y$, take $(u,v,w)=T(\ell,\ell,y)$ and choose
a triple attaining $f(y/\ell)$. These weighted triangles may be placed on extra copies if a
triple is selected more than once. The widths sum to $1/2$, and
the chord slopes are decreasing. Thus these weights meet (5)
and attain (7), since averaging a slope inside a linearity
interval of $f$ costs nothing. This proves (8). In particular
the upper bound by $Z$ is exact on every three-site metric.
Indeed choose a maximizing law $p$ and put weights $4p_ip_j$ on
the identity copy alone. They score $Z(D)$ and satisfy $L_3\le1$
by pushing $p$ to the tips under any assignment. The reverse
bound follows from (1).

\section{A sufficient condition with shared vertices}

\begin{proposition}
Allow the weights to be a sum of triangles on the same vertex
set with possible overlaps, plus separate edge terms. An edge
term has $v=w=0$. Then $B_{\rm PZ}(W)=L_3(W)$ if one can realize
the following assignments
simultaneously for each prefix of the ratio order in Section~3, including
the empty prefix. The coloring may depend on the prefix.

\begin{itemize}
\item On each included triangle, send the edges of weights $u,v,w$
  to color pairs $12,13,23$, respectively.
\item On each excluded triangle send both heavy edges to $12$ and
  collapse the light edge. Send separate edges to $12$.
\end{itemize}

\end{proposition}
\begin{proof}
Choose any consistent ordering of tied edges within each triangle
and any fixed ordering of equal ratios for which the hypothesis
holds. Normalize $L_3(W)\le1$. Put $T=\sum_i(u_i+v_i)$ including
the separate terms. These colorings
give the needed prefix inequalities in (5) as explained there.
The empty prefix gives a cut of weight $T$. Use (6) term by term
regardless of overlaps and conclude as before. The criterion
also allows a different decomposition for different candidate
upper bounds, provided the graph weights and the hypotheses
are checked each time.
\end{proof}

For example a common hub can meet both heaviest edges in every
triangle of an arbitrarily large bouquet, with arbitrary
bipartite attachments meeting the triangles only at that hub. More generally take two
vertex classes and any weighted bipartite graph between them.
Add triangles, each with heaviest edge across the classes,
second edge from its first-class vertex to a fresh vertex,
and third edge closing the triangle. In the empty prefix use
color 2 at every fresh vertex, switching to color 3 when its
triangle enters. A heaviest edge may be used many times.

This is a sufficient condition on the objective. Separate
triangle assignments in Section~4 need not agree at shared vertices.
For a different question about this compatibility, Grenfell
\cite{Grenfell} bounds the deficit in the Ptolemaic edge sum
for graphs with an edge partition into triangles and no proper
three-coloring. Here the prefix colorings are explicit hypotheses.

\section{A quartet together with the ambient diameter}
We next prove the second assertion of Theorem~\ref{graph}.
Use $K$ for four marked sites in a finite Ptolemy space of diameter
$L$. The sites may repeat. Let $W$ denote any nonnegative weighting
of their six pairs and let $W\sqcup c$ append a disjoint edge
of weight $c\ge0$. We claim
\[
                 W:D_{KK}+cL\le L_3(W\sqcup c)\,Z(D). \tag{Q1}
\]
As before, $c$ can represent the total weight of additional
bipartite components. Equivalently a mixture of tripods at price
$Z(D)$ can cover all six distances and supply expected diameter
at least $L$, by the same separation argument as in Section~4.
The central issue will be to recover a deficit at one site from
the slack at three other sites.

\subsection*{Three simultaneous perimeter savings}

It suffices throughout to take $L=1$, the zero case being
trivial. Choose diameter endpoints and put $A_i,B_i$ for
the two distances to site $i$, $H_i=A_i+B_i-1\ge0$. For each
$i$ in $K$ let $P_i$ be the perimeter of the triple omitting
$i$ and set
\[
                  E_i=2+\sum_{j\ne i} H_j-P_i .
\]
Then
\[
           E_i\ge0,\qquad \sum_{i\ne a} E_i\ge H_a
                           \quad(a\in K). \tag{Q2}
\]
The first assertion is the first five-site comparison from
Section~2,
or the diameter comparison in \cite[Lemma~10]{Wang}.
On any triple, the two distances at its center and the
opposite side are all at most one.

For the second assertion, relabel $a=0$ and write the other
indices as $1,2,3$. We need
\[
          \sum_{1\le i<j\le3}D_{ij}\ \le\
            2H_0+2\sum_{i=1}^3(A_i+B_i-D_{0i}). \tag{Q3}
\]
Put $\alpha=1-A_0,\ \beta=1-B_0$ with $\alpha+\beta\le1$.
By diameter and Ptolemy the $i$th summand on the right before
doubling is at least
\[
          g_i=\max(A_i+B_i-1,\ \alpha B_i+\beta A_i).
\]
Each $D_{ij}$ on the left is at most $A_i B_j+A_j B_i$.

Here is a finite verification by elementary expansion. First
take $\alpha+\beta<1$ and write
$\alpha=\xi /(1+\xi +\eta ),\ \beta=\eta /(1+\xi +\eta )$ with $\xi ,\eta \ge0$.
For each leaf we have $0\le A,B\le1\le A+B$. On either side
of the switch in $g$ the following lower bound on the slack
\[
  2(1-\alpha-\beta+\sum g_i)-\sum_{i<j}(A_i B_j+A_j B_i)
\]
is affine in that leaf separately. Minimize successively at
vertices of the two pieces. These vertices depend only on
$\alpha,\beta$, so each replacement preserves the choices
available at the other leaves. The switch line
$(1-\beta)A+(1-\alpha)B=1$ meets the top and right edges
at the two fractional points below. On $A+B=1$ the left side is
$1-\beta A-\alpha B$, so equality occurs only at a corner unless
$\alpha=\beta=0$, when the whole edge is a tie.
The possibilities for $(A,B)$ are
\[
   (0,1),\quad(1,0),\quad(1,\eta /(1+\eta )),\quad(\xi /(1+\xi ),1),\quad(1,1).
\]
The last can be replaced by the third without increasing the
slack, since along this segment the slope in $B$ is
$2-\sum_{j\ne i}A_j\ge0$. Number the first four choices 0 to 3.
With $U=1+\xi ,V=1+\eta ,N=1+\xi +\eta $, the values after substitution,
up to permutations and exchanging the endpoints, are

\begin{center}
\begin{tabular}{cccc}
\toprule
Choices & Slack & Choices & Slack\\
\midrule
 000 & $2(3\xi +1)/N$ & 001 & $2\xi /N$ \\[2pt]
 002 & $2\xi (2\eta +1)/(VN)$ & 003 & $2(2\xi +1)/N$ \\[2pt]
 012 & $\eta /V$ & 022 & $2\xi\eta/(VN)$ \\[2pt]
 023 & $\xi (2\xi\eta+\xi +3\eta +1)/(UVN)$ & 033 & $2U/N$ \\[2pt]
 222 & $2/N$ & 223 & $2\xi\eta/(UVN)$ \\[2pt]
\bottomrule
\end{tabular}
\end{center}
Continuity gives the boundary $\alpha+\beta=1$. This proves (Q2).

\subsection*{Root variables and a sufficient allocation}

Normalize $L_3(W\sqcup c)\le1$. The case $c=1$ forces
$W=0$ by the cuts. Fix $0\le c<1$. Denote the cuts in the
quartet by $d_i,d_{ij}$ for singleton and pair shores, so
$d_{ij}=d_{kl}$ on complementary pairs. Define
\[
 t_0=\sqrt{1-c},\quad u_i=\sqrt{t_0^2-d_i},\quad
 v_{ij}=\sqrt{t_0^2-d_{ij}},\qquad \bar x=\sqrt{x^2+c}.
\]
These are real by adding the separate edge across each cut.
For every distinct $i,j$,
\[
  \bar u_i+u_j+v_{ij}\ge1,\qquad u_i+u_j+\bar v_{ij}\ge1. \tag{Q4}
\]
Use blocks $i,j,kl$, placing the separate edge between the two
blocks whose roots are unbarred, in the
partition test of Section~1.
Also
\[
        \sum_i u_i^2=t_0^2+\sum_{ij|kl}v_{ij}^2 \tag{Q5}
\]
because the sums of the four singleton and three pair cuts
each count every edge twice.

Choose $0\le t\le t_0$, $r=1-t$ and $q_i\ge0$ summing to $t$.
Require
\[
   |t-2q_i|\le u_i,\qquad |t-2q_i-2q_j|\le v_{ij}. \tag{Q6}
\]
If $t=t_0$ this suffices, as shown below. Otherwise define
\[
    h=\frac{t_0^2-t^2}{4r},\qquad
    b_i=\frac{u_i^2-(t-2q_i)^2}{4r}.
\]
We will find $\lambda_i$ with
\[
     0\le\lambda_i\le b_i,\quad \sum\lambda_i=h,\qquad
     h-\lambda_i\le q_i \tag{Q7}
\]
allowing one exception $a$ to the last condition, where instead
\[
              h-\lambda_a-q_a\le\min_{j\ne a}\lambda_j. \tag{Q8}
\]

\textbf{Why this suffices.} On each cut of $K$ compare $W$ with
the sum of product edges $4q_iq_j$ and triangles of weight
$2r\lambda_i$ on each of the three edges omitting $i$.
Every pair cut in the sum has value
$t^2-(t-2q_i-2q_j)^2+4rh\ge d_{ij}$.
Each singleton cut has value
$t^2-(t-2q_i)^2+4r(h-\lambda_i)\ge d_i$.
At $t=t_0$ take $h=0$ and $\lambda=0$ throughout.

These inequalities compare scores on every four-point metric by
the classical four-point cut decomposition (see
\cite[proof of Corollary~6(i)]{Wang}).
Indeed label so $D_{12}+D_{34}$ is the largest opposite sum.
Use weight zero on split $12|34$ and on either other split use
half the largest sum minus half its own opposite sum. The
remaining distances are additive in the two endpoints since
the three opposite sums agree. The singleton coefficient at 1
is $(D_{13}+D_{14}-D_{34})/2$, nonnegative by triangle, and
likewise at the other sites.

Now assign mass $q$ to the quartet and mass $r/2$ to each
diameter endpoint, adding masses at coincidences. Twice this
law's quadratic form is
\[
     4\sum_{i<j}q_iq_jD_{ij}+1-t^2+2r\sum_j q_jH_j.
\]
Subtract the comparison score and $c$. As $1-t^2-c=4rh$,
the result is
\[
           2r\left[\sum_j(q_j-h+\lambda_j)H_j+
                                    \sum_i\lambda_i E_i\right].
\]
It is nonnegative by (Q2), (Q7) and (Q8). Thus (Q1) holds once
the allocation has been found. We used a global diameter, so
the separate edge in the original placement may be shorter.

\subsection*{Finding the masses}

Use the minimum over the following three families, with six
choices of the pair and four choices of the distinguished site.
\[
    \tau =\min\left\{\tfrac12\sum_i u_i,\quad
                 u_i+u_j+v_{ij},\quad
                 2u_i+\sum_{j\ne i}v_{ij}\right\}. \tag{Q9}
\]
We will take $t=\min(\tau ,t_0)$. If $\tau \ge t_0$, it suffices to
construct (Q6) with total $\tau $, then scale all masses by $t_0/\tau $.
Indeed $\sigma=t_0/\tau \le1$ gives $|t_0-2\sigma q_i|
=\sigma|\tau -2q_i|\le u_i$ and likewise for pairs, with $\tau \ge t_0>0$.
For $\tau <t_0$ we use
\[
   \sum_i b_i\ge h,\qquad
     b_i\ge h-q_i\quad\Longleftrightarrow\quad
                    d_i\le4q_i(1-q_i). \tag{Q10}
\]
The first follows from (Q5), the pair comparisons in (Q6), and
\[
       \sum_i(t-2q_i)^2=t^2+\sum_{ij|kl}(t-2q_i-2q_j)^2
\]
by expansion. It only needs the pair comparisons, and is equality
if those are equalities. In particular this sum inequality remains
valid even with signed $b_i$ if only the pair tests hold. The second is direct substitution.

\subsection*{First case. The sum}

Suppose $\tau =\frac12\sum u_i$. Set $2q_i=\tau -u_i$, for now
allowing signs. The masses sum to $\tau $. Each pair deviation
has absolute value $|u_i+u_j-\tau |\le v_{ij}$ by the two pair
entries of (Q9) on complementary shores. The square identity
with total $\tau $ and (Q5) give $\tau ^2\ge t_0^2$. Thus all $q_i$
are nonnegative, and scaling proves the claim.

\subsection*{Second case. A distinguished site}

Suppose $\tau =2u_a+\sum_{j\ne a}v_{aj}$. Take
\[
         2q_a=\tau -u_a,\qquad 2q_j=u_a+v_{aj}\quad (j\ne a).
\]
They sum to $\tau $ and $q_a$ is largest. The pair comparisons are
equalities in absolute value. The singleton comparisons follow
from $0\le \tau -2q_j\le u_j$ by the pair entries of (Q9).

For $\tau <t_0$, take $\lambda=b$ since there is equality in
the first part of (Q10). For $j\ne a$,
\[
             1-\bar u_j\le u_a+v_{aj}=2q_j\le \tau \le1
\]
by (Q4). This proves (Q7) at these three sites by (Q10).
Since $q_a\ge q_j$ and $b_a=0$, it also gives
$\lambda_j\ge h-q_j\ge h-q_a$, as required in (Q8).
This is the case using the simultaneous savings.

\subsection*{Third case. A pair}

Suppose $\tau =a+b+z$ with $a=u_i,b=u_j,z=v_{ij}$.
For the other sites $k,l$ put $x=v_{ik},y=v_{jk}$.
Set $2q_i=b+z,\ 2q_j=a+z$. It remains to split
$2(q_k+q_l)=a+b$. The pair comparisons in (Q6) with total $\tau $
are exactly
\[
    w=2q_k\in J=[a-x,a+x]\cap[b-y,b+y]\cap[0,a+b],
           \qquad 2q_l=a+b-w .
\]
Specifically, $\tau -2q_i-w=a-w$ and $\tau -2q_j-w=b-w$.
The interval is nonempty since $|a-b|\le x+y$ by the two distinguished site entries in (Q9). Under $w\mapsto a+b-w$
the roles of $x,y$ are exchanged. Every mass is at most $\tau /2$.

We have $u_k\ge z$. Otherwise $x\ge b+z-u_k>b$ and
$y\ge a+z-u_k>a$ by (Q9). Substitution in (Q5) gives
$t_0^2<u_l^2$, impossible. Similarly $u_l\ge z$. Consequently
the upper end of $J$ is at least $\tau -u_k$ by (Q9), and at least
$1-\bar u_k$ by (Q4) applied to $ik,jk$ and by
$a+b+\bar z\ge1$, since $\bar u_k\ge\bar z$.
The reflected interval has the same properties for $l$.

If $\tau \ge t_0$, it suffices to satisfy
$w\ge \tau -u_k,\ a+b-w\ge \tau -u_l$ together. This is possible
since $2\tau\le a+b+u_k+u_l$ by (Q9). This finishes (Q6) with
total $\tau $ in this case.

For $\tau =t<t_0$ we require both stronger bounds
\[
      2q_n\ge\max(t-u_n,1-\bar u_n)\quad(n=k,l). \tag{Q11}
\]
We have $q_i,q_j,q_k+q_l\ge h$. Indeed (Q4) gives
$\bar a-a,\bar b-b,\bar z-z\ge r$. Thus for each
$X=a,b,z$ we have $c\ge2rX+r^2$, or $(t-X)/2\ge h$.

If (Q11) were impossible, since each bound is individually
possible at its end of $J$, some $w\in J$ would violate
\textbf{both} strictly. There $b_n<(h-q_n)_+$ at both sites
by the definition of $b_n$ and (Q10), using $2q_n\le t$.
But $b_i=b_j=0$, so
\[
   h\le b_k+b_l<(h-q_k)_++(h-q_l)_+\le h,
\]
a contradiction. Choose $w$ satisfying (Q11). The singleton bounds for $i,j$ are equalities.
This proves all of (Q6). The same calculation now gives $b_n\ge(h-q_n)_+$
for $n=k,l$. Split $h$ between $\lambda_k,\lambda_l$ in the
intervals $[(h-q_n)_+,b_n]$. Their lower endpoints sum to at
most $h$ and the upper ones to at least $h$. Taking
$\lambda_i=\lambda_j=0$ proves (Q7) and finishes the proof.

\subsection*{Why the exception matters}
Take $W_{0i}=4/25$, $W_{ij}=1/10$ for $i,j>0$ and $c=12/25$.
Here $t_0=\sqrt{13}/5$, $u_0=1/5$, $u_i=2/5$ for $i>0$
and $v_{ij}=0$. These data satisfy the partition test for all
placements of the extra edge. For three nonempty quartet blocks
use (Q4). For two, a third color used by the extra edge gives
a root sum at least $\sqrt{c}+\sqrt{1-c}\ge1$, since the
quartet cut is at most $1-c$. With at most two colors overall
only the cut bound is needed. If the quartet is monochromatic
only the extra edge contributes. The distinguished site rule gives
$q_i=1/10$ at all four sites, $r=3/5$, $h=3/20$,
$\lambda_0=0$ and $\lambda_i=1/20$ elsewhere.
Then (Q7) alone would fail at zero. Inequality (Q8) holds with
equality. In fact no choice satisfies (Q6) and all of (Q7).
The pair roots vanish, forcing $q_i=t/4$ for each $i$ and
$t\le2u_0=2/5<t_0$. Summing the four lower bounds in (Q7)
would give $3h\le t$, or $t^2-4t+39/25\le0$. This requires
$t\ge2-\sqrt{61}/5>2/5$. Thus the exception genuinely enlarges
the range of this allocation argument.

The argument supplies a common assignment for disconnected support
without imposing a common position on different copies of a vertex
in the independent triangle problem. When triangles share vertices,
such agreement is an additional constraint, as in Section~5.

\section*{Research process}
Josh Winters directed this research. AI agents developed the arguments,
wrote and tested code, and prepared the manuscript using OpenAI Codex.
The finite expansions used in the quartet argument are included above.
Claude Fable 5.2 and Claude Opus 5.5 independently reviewed
successive drafts. The tensor inputs were clarified after review.
No human verification of the mathematics is claimed.

\end{document}